\documentclass[11pt]{amsart}
\usepackage{mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A counterexample to the Barker--Larman problem in dimension three},
  pdfauthor={Sihan Chen},
  pdfkeywords={Barker--Larman problem, geometric tomography, Legendre polynomials}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[1]
\title[The Barker--Larman problem in dimension three]{A counterexample to the Barker--Larman problem in dimension three}
\author{Sihan Chen}
\address{Chongqing Bashu Science City Secondary School: ChongQing, CN}
\email{3565586261@qq.com}
\subjclass[2020]{Primary 52A20, 44A12. Secondary 33C45, 11J86}
\keywords{Barker--Larman problem, parallel sections, Legendre polynomials,
          geometric tomography, small divisors}

\begin{document}
\begin{abstract}
We construct an origin-symmetric convex body of revolution in
\(\R^3\), with real-analytic boundary and positive principal
curvatures, whose planar sections tangent to a concentric inner ball
all have the same area. The body is nonspherical and has the same
section data as a centered ball. The construction bifurcates from
the unit ball at height \(1/\sqrt{3}\), where degree two is the only
even Legendre resonance. We construct approximate solutions to
arbitrary order and correct them by a Newton iteration on nested
closed parameter sets. A finite-order reduction of the linearized
section operator and measure estimates for its small divisors
provide the inverse bounds needed for convergence.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

Write \(B\) for the closed unit ball of \(\R^3\) and set
\(H(u,h)=\{z\in\R^3:z\cdot u=h\}\) for \(u\in S^2\), \(h>0\).
The planes \(H(u,h)\) are precisely the supporting planes of \(hB\).
Barker and Larman \cite[Conjecture~2, p.~81]{BL} asked whether a
convex body containing a prescribed inner body in its interior is
determined by the section volumes on the supporting hyperplanes of the
inner body. We consider the spherical-inner-body case.

\begin{theorem}\label{thm:BL}
For every \(t>0\), there exist two distinct origin-symmetric convex
bodies \(K,L\subset\R^3\)
with real-analytic boundaries and positive principal curvatures, both
strictly containing \(tB\), such that
\[
 \area(K\cap H(u,t))=\area(L\cap H(u,t))
 \qquad\text{for every }u\in S^2.
\]
The body \(L\) is a centered ball and \(K\) is an origin-symmetric,
nonspherical body of revolution. Such pairs can be chosen with radial
functions arbitrarily close in any prescribed \(C^m\) norm. They satisfy
\(\vol(K)>\vol(L)\).
\end{theorem}

Yaskin proved uniqueness when the two outer bodies are polytopes
\cite[Theorem~2.1]{Yaskin}. Matthews \cite[Theorem~1.1]{Matthews} extended planar
polygon reconstruction to sections supporting a piecewise-analytic
hedgehog. In dimension three, Yaskin and Yaskina obtained uniqueness
with a ball as the comparison body under an equal-volume assumption
\cite{YY}. The volume ordering in Theorem~\ref{thm:BL} follows from a
strict moment inequality. Kurusa and \'Odor \cite[Theorem~5.3]{KurusaOdor}
give rigidity when section data and cap volumes agree with those of
a centered ball. Makai and Martini \cite[Theorem~1]{MakaiMartini}
recover the first radial variation of a smooth outward deformation
from the asymptotics of sections tangent to the body being deformed.
Here the cutting sphere stays strictly inside both outer bodies,
at a radius asymptotic to \(1/\sqrt3\) times the comparison radius.
Fish, Ryabogin, Sun and Yaskin \cite[Theorem~6.2]{FRSY}
prove uniqueness for fixed bodies when their section functions agree
on infinitely many heights with an accumulation point inside the
common radial interval. Theorem~\ref{thm:BL} concerns one prescribed
height for each pair of bodies.

Morales-Amaya \cite[Theorem~1]{Morales} studies the shape of each
section. The hypothesis there requires centrally symmetric sections
tangent to a suitable inner ball which excludes the center of the
outer body. Here the inner ball is concentric and the data are the
areas of the sections.

Haddad and Ryabogin \cite[Theorem~1]{HR} proved a rigidity result in
dimension four for an arithmetically specified set of constant section
volumes. Haddad \cite[Theorem~1]{Haddad} constructed four-dimensional
examples with section volumes constant to arbitrarily high finite
order. Knowledge Sense subsequently gave exact constructions in all
dimensions \(d\ge4\) \cite[Theorems~1.1--1.3]{KSExact}, and proved in a
companion preprint \cite[Theorem~1.1]{KSFormal} that Haddad's
specified four-dimensional series has zero radius of convergence.
Part~II of \cite{KSExact} treats the degree-two resonance for
\(d\ge5\) using dimension-dependent normalizations and
estimates for the effective diagonals. In dimension three the
section derivative has Legendre multipliers at the ball. We
prove isolation at \(1/\sqrt3\) and use its exact weighted
section operator to obtain an order-eight remainder after
finite diagonal reduction.

The existence proof uses chord coordinates, finite-order diagonal
reduction, and parameter exclusion. The strategy follows the approach
of de Groot and Price \cite[Sections~3--5]{DGP} for the floating-body
equation. Here we establish the estimates for the section-area
operator and compute the critical equations for the degree-two
resonance. The parameter \(a\) ranges over compact sets of
asymptotically full relative measure. For each \(a\) in such a set
the resulting boundary is real analytic in the spatial variables.

\begin{theorem}[Volume-normalized solutions]\label{thm:main}
Let \(P_2(s)=(3s^2-1)/2\), let \(x\) be the meridian angle measured
from the axis of revolution, and put
\[
 h_* =\frac1{\sqrt3},\quad a_* =\arccos h_*,\quad
 h_1=\frac1{7\sqrt3},\quad a_1=\frac{3}{28\sqrt2}.
\]
For every sufficiently small \(\tau>0\) there is a compact set
\(G_\tau\subset I_\tau=[a_*+\tau,a_*+2\tau]\) with
\(|I_\tau\setminus G_\tau|=o(\tau)\) as \(\tau\downarrow0\).
For each \(a\in G_\tau\) there exist \(h_a,\nu_a>0\) and an
origin-symmetric, nonspherical body of revolution \(K_a\), with
real-analytic boundary and positive principal curvatures, such that
\[
 \begin{gathered}
 \vol(K_a)=4\pi/3,\qquad h_aB\subset\operatorname{int}K_a,\\
 \area(K_a\cap H(u,h_a))=\nu_a\qquad(u\in S^2).
 \end{gathered}
\]
The radial functions, expressed in the meridian angle, are analytic
on a common positive strip. On a possibly smaller fixed strip,
uniformly over \(a\in G_\tau\), they satisfy
\begin{equation}\label{eq:main-asym}
\begin{aligned}
 \rho_a(x)&=1+\varepsilon_aP_2(\cos x)+O(\tau^2),\\
 h_a&=h_*+h_1\varepsilon_a+O(\tau^2),\\
 \varepsilon_a&=(a-a_*)/a_1+O(\tau^2).
\end{aligned}
\end{equation}
Here \(\varepsilon_a\) is the degree-two Legendre coefficient of
\(\rho_a-1\). The parameter \(a\) is half the increment between
meridional endpoints of a section in the coordinates of
Section~\ref{sec:chords}.
\end{theorem}

The proof first constructs a polynomial seed and computes the drift
of \(a\) from \(a_*\). In chord coordinates the linearization splits
into a normal operator of weighted spherical section type, a tangential
difference operator, and two scalar equations. Two oscillatory
factors of the normal operator are kept exact in the finite-order
reduction. The resulting diagonal can be controlled on large closed
parameter sets, and its inverse composed with the remainder is small.
Section~\ref{sec:iteration} gives the Newton iteration, including
the strip allocation and the total measure discarded. The comparison
with a ball is proved in Section~\ref{sec:comparison}.

\section{The degree-two Legendre resonance}\label{sec:arithmetic}
Write $P_l(1)=1$ for the Legendre normalization, and put
\[
 h_*=3^{-1/2},\qquad a_*=\arccos h_*,\qquad
 \sigma_*=\sin a_*=\sqrt{2/3}.
\]
We use Holt's change of variables \cite{Holt} and the degree
interpolation approach of Kadets and Mangoubi \cite[Sections~2 and~4]{KM}.
The calculation at the specific value $h_*$ determines the zeros
in each of four residue classes.
Deng's preprint \cite[Theorem~1.1]{Deng} claims the irreducibility of
all even Legendre polynomials over \(\mathbb Q\), which would also
give the isolation below. The special-height calculation supplies
the arithmetic input directly.

\begin{lemma}\label{lem:isolation}
For every integer $m\ge0$,
\[
 P_{2m}(1/\sqrt3)=0\quad\Longleftrightarrow\quad m=1.
\]
Moreover $a_*/\pi$ is irrational, and there exist fixed constants
$\gamma_*>0$ and $\tau_*<\infty$ such that
\[
 |\sin(ja_*)|\ge\gamma_*(1+|j|)^{-\tau_*}
 \qquad(0\ne j\in\mathbb Z).
\]
\end{lemma}
\begin{proof}
Define
\[
 H_m(z)=\sum_{k=0}^m\frac{\binom mk^2}{\binom{2k}k}z^k.
\]
Holt's identity \cite{Holt}, in the normalization of
\cite[Section~2.2, (3)--(4)]{KM}, gives
\[
 H_m(z)=\binom{2m}m^{-1}(z-4)^m
 P_{2m}\!\left(\sqrt{\frac z{z-4}}\right).
\]
There is no choice of square root in this identity, since $P_{2m}$
is even. In particular
\begin{equation}\label{eq:Holt-special}
 H_m(-2)=\frac{(-6)^m}{\binom{2m}m}P_{2m}(1/\sqrt3).
\end{equation}

Let $v$ be the $2$-adic Gauss valuation of a polynomial in $u$,
normalized by $v(2)=1$, and let $s_2(k)$ count the binary digits
equal to one in $k$. For $r=0,1,2,3$ consider
\[
 F_r(u)=\sum_{k\ge0}T_{r,k}(u),\qquad
 T_{r,k}(u)=\frac{(-2)^k}{\binom{2k}k}\binom{r+4u}{k}^{\!2}.
\]
For $k\ge1$, counting the factors divisible by $2$ and by $4$ in
$\prod_{j=0}^{k-1}(r+4u-j)$ gives
\[
 v(T_{r,k})=2S_r(k)-k+s_2(k),
\]
where
\[
\begin{array}{ll}
 S_0(k)=\lceil k/2\rceil+\lceil k/4\rceil,&
 S_1(k)=\lfloor k/2\rfloor+\lfloor(k+2)/4\rfloor,\\
 S_2(k)=\lceil k/2\rceil+\lfloor(k+1)/4\rfloor,&
 S_3(k)=\lfloor k/2\rfloor+\lfloor k/4\rfloor.
\end{array}
\]
Indeed a linear factor $4u+c$ has Gauss valuation
$\min(2,v_2(c))$, also when $c=0$, while
$v_2(k!)=k-s_2(k)$ and $v_2\binom{2k}k=s_2(k)$.
For $k=4q+d$ with $0\le d\le 3$, the valuation is
$2q+s_2(k)$ plus the entry in the following table.
\[
\begin{array}{c|rrrr}
 r\backslash d&0&1&2&3\\ \hline
0&0&3&2&3\\
1&0&-1&2&1\\
2&0&1&0&3\\
3&0&-1&0&-1
\end{array}
\]
In particular, the valuations tend to $+\infty$ at least linearly in $k$.
Thus each series converges in the Tate algebra $\mathbb Q_2\langle u\rangle$.
For a nonnegative integer $j$, it specializes to
$F_r(j)=H_{r+4j}(-2)$, since the binomial coefficients truncate.

We now determine the zeros on $\mathbb Z_2$ by explicit units.
For $r=0$, all terms with $k\ge1$ have valuation at least three.
For $r=2$ they have valuation at least one. Consequently
\[
 F_0\equiv1\pmod8,\qquad F_2\equiv1\pmod2
 \quad\hbox{in }\mathbb Z_2\langle u\rangle.
\]
For $r=3$, the terms with $k\ge4$ have valuation at least three,
and $1+T_{3,1}=1-(3+4u)^2$ is divisible by eight. Directly,
\[
 T_{3,2}+T_{3,3}
 =\frac4{45}(3+4u)^2(1+2u)^2(7-4u-8u^2).
\]
It follows that $F_3/4\equiv1\pmod2$. These three functions
therefore have no zeros in $\mathbb Z_2$.

Finally $1+T_{1,1}=-8u-16u^2$. Each $T_{1,k}$ for $k\ge2$
is divisible by $u^2$. For $k=2,3,4,5$ the quotients
$T_{1,k}/(8u^2)$ are respectively
\[
 \frac{(4u+1)^2}{3},\qquad
 -\frac{(4u-1)^2(4u+1)^2}{45},
\]
\[
 \frac{(2u-1)^2(4u-1)^2(4u+1)^2}{315},\qquad
 -\frac{(2u-1)^2(4u-3)^2(4u-1)^2(4u+1)^2}{14175}.
\]
All four are integral and congruent to one modulo two. For
$k\ge6$, $v(T_{1,k})\ge5$. Dividing by $u^2$ preserves
the Gauss valuation. Hence
\[
 F_1(u)=-8u+16u^2G(u),\qquad G\in\mathbb Z_2\langle u\rangle.
\]
The factor $1-2uG(u)$ is a unit at every $u\in\mathbb Z_2$,
so $F_1$ has exactly the zero $u=0$ there. Combining the four
residue classes with \eqref{eq:Holt-special} proves the isolation.

For the last assertion,
\[
 \zeta=e^{2ia_*}=\frac{-1+2i\sqrt2}{3},\qquad
 \zeta+\zeta^{-1}=-\frac23.
\]
A root of unity and its inverse are algebraic integers, so their
sum cannot be the nonintegral rational number $-2/3$.
Hence $a_*/\pi$ is irrational. Choose $q_j\in\mathbb Z$ so that
$|ja_*-q_j\pi|\le\pi/2$. With the fixed logarithms
$\log\zeta=2ia_*$ and $\log(-1)=i\pi$, the nonzero linear form
$j\log\zeta-2q_j\log(-1)$ has coefficients of size $O(1+|j|)$.
Matveev's bound \cite[Corollary~2.3]{Matveev} gives a polynomial
lower bound for its absolute value. The inequality
$|\sin y|\ge 2|y|/\pi$ on $[-\pi/2,\pi/2]$ transfers this bound
to $|\sin(ja_*)|$.
\end{proof}

\section{Formal solutions and the parameter drift}\label{sec:formal}

A zonal radial function is written as \(\rho(\omega)=\rho(\omega_1)\)
when its argument is a cosine. Write \(A_\rho(u,h)\) for the section
area of the radial body. We also write \(P_l\) for the zonal function
\(\omega\mapsto P_l(\omega_1)\) or its angular expression
\(P_l(\cos x)\). Denote by \([g]_l\) the coefficient
of \(P_l\) in a zonal function \(g\), and by \(\av g\) the average of
a periodic function in its angle variable. Set
\[
 f(x)=P_2(\cos x),\qquad
 \mu=\av f=\frac14,\qquad
 f^2=\frac15 P_0+\frac27 P_2+\frac{18}{35}P_4.
\]
The last identity is in the Legendre basis. In particular,
\([f]_0=0\) and \([f^2]_0=1/5\).

For \(h\) near \(h_*\) define
\[
 (S_h g)(u)=\int_{S^2}\delta(u\cdot\omega-h)g(\omega)\dd\omega,
 \qquad S_h P_l=s_l(h)P_l,\qquad s_l(h)=2\pi P_l(h).
\]
Here \(\delta\) is the Dirac distribution and \(\dd\omega\) is surface
measure. The multiplier follows from the Funk--Hecke formula
\cite[Theorem~1.2.9]{DaiXu}. In
dimension three the coordinate \(t=u\cdot\omega\) gives
\(\dd\omega=\dd t\,\dd\varphi\), so the multiplier for a continuous
zonal kernel \(p(t)\) is \(2\pi\int_{-1}^1p(t)P_l(t)\dd t\).
Approximating \(\delta(t-h)\) gives the displayed multiplier.
In particular \(s_2'(h_*)=2\pi\sqrt3\).

\begin{lemma}\label{lem:formal}
There is a unique formal, even zonal radial series with
\([\rho-1]_2=\varepsilon\), beginning at
\(\rho=1+\varepsilon f+O(\varepsilon^2)\), such that
\(\vol(K_\rho)=4\pi/3\) and \(A_\rho(u,h)=\nu\) as formal series,
with \(h(0)=h_*\) and \(\nu(0)=\pi(1-h_*^2)\). All radial
coefficients are polynomials in the polar cosine. It satisfies
\begin{equation}\label{eq:firstterms}
 \begin{aligned}
 h&=h_*+h_1\varepsilon+O(\varepsilon^2),\\
 [\rho-1]_0&=-\tfrac15\varepsilon^2+O(\varepsilon^3),\\
 [\rho-1]_4&=\tfrac{27}{245}\varepsilon^2+O(\varepsilon^3).
 \end{aligned}
\end{equation}
It has a formal meridional reparametrization
\(x\mapsto x+\varepsilon w_1(x)+O(\varepsilon^2)\) by odd
\(\pi\)-periodic trigonometric polynomials, and a formal parameter
\(a\), for which every chord with endpoints labeled \(x\pm a\)
has distance \(h\) from the origin. Their first terms are
\begin{equation}\label{eq:adrift}
 a=a_*+a_1\varepsilon+O(\varepsilon^2),\qquad
 w_1(x)=-\frac{3}{16}\sin(2x).
\end{equation}
For any positive integer \(N\), truncation and formal inversion of
\eqref{eq:adrift} give meridian, height and area seeds depending
polynomially on \(a-a_*\), with residual \(O((a-a_*)^{N+1})\)
in the chord equations of Section~\ref{sec:chords}.
\end{lemma}

\begin{proof}
The radial formula for the section area, interpreted by coarea, is
\begin{equation}\label{eq:radial-delta}
 A_\rho(u,h)=
 \int_{S^2}\int_0^{\rho(\omega)}
    r^2\delta(r\,\omega\cdot u-h)\dd r\dd\omega.
\end{equation}
The section of the reference sphere is transverse since \(h_*<1\).
The boundary of nearby sections can be solved for in polar
coordinates centered at \(hu\) in the section plane. For a unit
\(v\perp u\), solve
\[
 \sqrt{h^2+r^2}-\rho\bigl((hu+rv)/\sqrt{h^2+r^2}\bigr)=0 .
\]
At the ball the derivative with respect to the planar radius is
\(r>0\) at \(h^2+r^2=1\). Thus derivatives of
\eqref{eq:radial-delta} at the ball may be computed by distributional
differentiation of the moving radial upper limit. If
\(t=\omega\cdot u\), one differentiation gives \(S_h\). For two
directions \(g_1,g_2\), the kernel at the second differentiation is
\(2\delta(t-h)+t\delta'(t-h)\). Using
\((t-h)\delta'(t-h)=-\delta(t-h)\) gives
\begin{equation}\label{eq:second-var}
 D_\rho^2 A_{1}(u,h)[g_1,g_2]
   =(S_h-hS_h')(g_1g_2)(u).
\end{equation}
Here and below a prime on \(S_h\) denotes differentiation in the
physical height \(h\). At any finite higher order the kernel in
\eqref{eq:radial-delta} is a finite linear combination of derivatives
\(\partial_h^j\delta(t-h)\) with scalar coefficients depending on
\(h\). This follows by repeatedly differentiating in \(r\) and using
\((t-h)\delta^{(j)}(t-h)=-j\delta^{(j-1)}(t-h)\).
The spherical multipliers therefore preserve polynomial inputs.

Subtract the spherical mean of the section equation and write
\(\rho=1+\varepsilon f+\varepsilon^2g+\cdots\) and
\(h=h_*+h_1\varepsilon+\cdots\). The order-two equation is the
nonconstant part of
\begin{equation}\label{eq:quadratic}
 S_{h_*}g+\frac12(S_{h_*}-h_*S'_{h_*})(f^2)
                       +h_1 S'_{h_*}f=0 .
\end{equation}
Its \(P_2\) coefficient is
\(s_2'(h_*)(h_1-h_*/7)\). The volume condition
\(\frac13\int_{S^2}\rho^3\dd\omega=4\pi/3\) gives
\([g]_0=-[f^2]_0=-1/5\). In degree four, inserting
\(P_4(h_*)=-7/18\) and \(h_*P'_4(h_*)=-5/9\) in
\eqref{eq:quadratic} gives \([g]_4=27/245\).
For order \(j\ge2\), the new radial coefficient \(g_j\) enters
the nonconstant equation by \(S_{h_*}g_j\). The as yet undetermined
height coefficient of order \(j-1\) enters by a scalar multiple of
\(S_{h_*}'f\). The height coefficient of order \(j\) contributes
only to the constant section coefficient. Lemma~\ref{lem:isolation}
solves each noncritical even Legendre equation. The critical equation
determines the height coefficient of order \(j-1\) since
\(s'_2(h_*)\ne0\). Volume determines \([g_j]_0\), while
\([g_j]_2=0\) fixes the chosen amplitude. Once the radial and
height series are known, the spherical mean gives the area series
\(\nu\). This proves the induction.

Put \(e_r(x)=(\cos x,\sin x)\), \(e_\theta(x)=(-\sin x,\cos x)\),
and let \(T_ag(x)=g(x+a)\). For the reference chord at \(x\), the
normal is \(e_r(x)\) and the midpoint is \(h_*e_r(x)\). Its
first-order distance variation is the average of the normal
components of the two endpoint variations. The radial variations
give \(\tfrac{h_*}{2}(T_{a_*}+T_{-a_*})f\). A tangent vector at
\(x+a_*\) has scalar component \(-\sigma_*\) along \(e_r(x)\),
and the tangent vector at \(x-a_*\) has component \(\sigma_*\).
The change in the two labels is \(\pm a_1\varepsilon\).
The distance equation at order one is consequently
\[
 \frac{h_*}{2}(T_{a_*}+T_{-a_*})f
 -\frac{\sigma_*}{2}(T_{a_*}-T_{-a_*})w_1
 -\sigma_*a_1=h_1 .
\]
Its mean gives \(a_1=(h_*\mu-h_1)/\sigma_*=3/(28\sqrt2)\).
For the mode \(\cos(2x)\), the equation uses
\(f=1/4+(3/4)\cos(2x)\),
\(\cos(2a_*)=-1/3\), and
\((T_{a_*}-T_{-a_*})\sin(2x)=2\sin(2a_*)\cos(2x)\).
It gives the stated \(w_1\). At each order the operator on the
new reparametrization and on the new angle coefficient is the
same linear difference operator and constant term above. The
forcing is a finite even, \(\pi\)-periodic Fourier sum because
the distance is obtained from the endpoints by dot products,
a square root with nonzero reference value, and division by
the chord length. The arithmetic lemma inverts the difference
operator from odd functions onto the even functions of zero mean,
frequency by frequency. The constant equation gives the angle
coefficient. Since \(a_1>0\), the formal inversion is possible.
Taylor truncation gives the last assertion. At fixed order the
analytic functions in the chord equations have a genuine Taylor
expansion near the reference configuration, as also shown by the
integral formulas in Section~\ref{sec:chords}.
\end{proof}

\section{Chord coordinates and the section derivative}\label{sec:chords}

\subsection{Coordinates and analytic norms}

We use a plane through the axis of revolution for meridians. Let
\(\gamma(x)=(X(x),Y(x))\) be close to \(e_r(x)\), with \(X\)
even, \(Y\) odd, and \(\gamma(x+\pi)=-\gamma(x)\). On
\((0,\pi)\) one has \(Y>0\) for meridians sufficiently close
in \(C^1\). Rotating \((X,Y)\) about the first axis gives the
radial body \(K_\gamma\). Real meridians close enough in \(C^2\)
give convex bodies with positive principal curvatures, as verified
at the end of Section~\ref{sec:iteration}. In a fixed neighborhood
of the reference meridian use the definitions
\begin{align}
 \gamma_\pm(x)&=\gamma(x\pm a),&
 L&=|\gamma_+-\gamma_-|,&
 n&=\frac{((\gamma_+-\gamma_-)_2,-(\gamma_+-\gamma_-)_1)}{L},
 \label{eq:chord-geometry}\\
 q&=n\cdot\gamma_+=n\cdot\gamma_-,&
 S&=|\gamma'|,& N&=(Y',-X')/S .
 \notag
\end{align}
Square roots in the complex domain use the analytic branches at
the reference values \(L=2\sin a\), \(S=1\). Write
\(n=(\cos\theta,\sin\theta)\) with \(\theta-x\) small,
and put \(n^\perp=(-\sin\theta,\cos\theta)\). Thus
\(\gamma_+-\gamma_-=L n^\perp\). The section is taken with
the three-dimensional normal \((n_1,n_2,0)\).
Let \(A_\gamma(x)\) be its area. The equation for
\(z=(\gamma,h,\nu)\) is
\begin{equation}\label{eq:F}
 \begin{aligned}
 F(z;a)&=(F_q,F_A,F_W)=(q-h,A_\gamma-\nu,W(\gamma)-4\pi/3),\\
 W(\gamma)&=-\pi\int_0^\pi Y^2X'\dd u .
 \end{aligned}
\end{equation}
We write displacements as
\(\delta\gamma=\psi N+w\gamma'\), with \(\psi\) even and
\(w\) odd, both \(\pi\)-periodic. The volume derivative is
\begin{equation}\label{eq:vol-der}
 \delta W(\psi)=2\pi\int_0^\pi\psi(u)S(u)Y(u)\dd u.
\end{equation}
Indeed a tangential displacement has zero normal speed, and the
area element of the surface of revolution is \(S Y\dd u\dd\varphi\).
Translations of the chord labels keep \(a\) fixed during
differentiation in \(z\). The equations of the preceding section
use \(a\) as the external parameter.

Fix a small positive upper strip width \(r_0\), and an integer
\(s_0\ge2\). For a complex, \(2\pi\)-periodic function
\(g(x)=\sum_m g_m e^{imx}\) put
\[
 \|g\|_{r,s}=\sum_m e^{r|m|}(1+|m|)^s|g_m|,\qquad 0<r\le r_0.
\]
We use the product norm for vectors, scalars and several angle
variables, with the double norm having weights
\(e^{r(|m|+|n|)}(1+|m|+|n|)^s\). Analogously, the zonal
coefficient norm is
\[
 \|g\|_{r,s}^{L}=\sum_{l\ge0} e^{rl}(1+l)^s|[g]_l|.
\]
The family norms on a closed set \(G\subset I_\tau\) replace
each coefficient modulus by
\( |c|_G^\#=\sup_G|c|+\tau\Lip_G(c)\), where
\(\Lip_G(c)=\sup_{a\ne b\in G}|c(a)-c(b)|/|a-b|\).
The analogous norm of a scalar is denoted by the same symbol.
The superscript \(\#\) on a norm denotes this convention,
including for double series and matrix coefficients.
Coefficient multiplication satisfies
\(|cd|_G^\#\le |c|_G^\#|d|_G^\#\).
All widths below are positive and bounded by \(r_0\).

Here are the estimates used in changing coordinates. Fourier
multiplication is bounded at width \(r\) by submultiplicativity
of the weights, and \(d\) derivatives cost
\(C_d\delta^{-d}\) across a width gap \(\delta\le1\).
A holomorphic function bounded on a strip of width \(r\) has
Fourier coefficients bounded by its supremum times \(e^{-r|m|}\).
Thus for \(r'<r\), passage between supremum and Wiener norms
costs at most a fixed power of \(r-r'\), also in two variables
and for coefficientwise parameter differences. Even series are
Chebyshev series through \(T_p(\cos x)=\cos(px)\).
Each \(P_l(\cos x)\) has Fourier bandwidth \(l\) and
real supremum at most one. Conversely \(T_p\) has Legendre
bandwidth \(p\) and
\[
 |[T_p]_l|\le
 \frac{2l+1}{2}\|T_p\|_{L^2[-1,1]}\|P_l\|_{L^2[-1,1]}
 \le (2l+1)^{1/2}.
\]
Both changes of coefficients are therefore bounded across a strip
gap with a fixed polynomial loss. A translated family
\(g(x+a)\) incurs at most one extra derivative for the
Lipschitz part, since
\( |e^{ima}-e^{imb}|\le |m||a-b|\).
Below we write \(\|\cdot\|_r\) for the angular norm with the
fixed index \(s_0\), and we indicate the Legendre version
explicitly when it is needed.

\subsection{An exact change of the azimuthal coordinate}

\begin{lemma}\label{lem:fixed-cut}
Put \(\xi=\cos x\), \(y=\cos u\), \(H=\sin x\sin u\), and
\(h_0=\cos a\). There are functions \(e(\xi,y)\) and
\(o(\xi,y)\), analytic in the two cosine coordinates and close
to one and zero respectively, such that
\begin{equation}\label{eq:division}
 \frac{n_1X(u)+n_2Y(u)-q}{\cos(u-x)-h_0}=e+Ho.
\end{equation}
With \(\chi=e^2-H^2o^2\), the shape derivative at the fixed
physical plane is
\begin{equation}\label{eq:Tgamma}
 (\mathcal T_\gamma\psi)(x)
  =\int_{S^2} b_\gamma(\xi,y)\psi(u)
                 \delta(\omega\cdot(e_r(x),0)-h_0)\dd\omega,
 \qquad
 b_\gamma=\frac{S(u)Y(u)}{\sin u\sqrt{\chi}} .
\end{equation}
The amplitude is positive on the real square and close to one.
It satisfies \(b_\gamma(-\xi,-y)=b_\gamma(\xi,y)\).
\end{lemma}

\begin{proof}
At \(u=x\pm a\) the numerator in \eqref{eq:division} vanishes
by the definition of \(q\). The two roots of the denominator
are simple and separated uniformly as \(a\) ranges in a compact
subinterval of \((0,\pi)\) about \(a_*\). The zeros hold for
complex \(x\), so the quotient extends analytically in \(x,u\).
Under the simultaneous reflection \((x,u)\mapsto(-x,-u)\) it is
unchanged. Taking its part even in each variable yields \(e\),
and dividing its part odd in each variable by \(\sin x\sin u\)
yields \(o\). An odd periodic function vanishes at \(0\) and
\(\pi\), so these divisions are removable. The two functions
are even in each angle separately and consequently have double
Chebyshev expansions. Reflecting \(x\) in
\eqref{eq:division} and comparing the even and odd parts gives
\begin{equation}\label{eq:evenodd-division}
 n_1X-q=e(\xi y-h_0)+H^2o,\qquad
 n_2Y=H\{e+o(\xi y-h_0)\}.
\end{equation}

Write a reference unit sphere point as
\(\omega=(\cos u,\sin u\,\eta,\sin u\,\eta_\perp)\) with
\(\eta^2+\eta_\perp^2=1\) and \(0\le u\le\pi\).
Let \(s=\xi y+H\eta\) and \(J=e-Ho\eta\).
At fixed \(x,u\) use the map on the azimuthal circle given by
\begin{equation}\label{eq:circle-map}
 \eta_{\rm old}=\frac{e\eta-Ho}{J},\qquad
 \eta_{\perp,\rm old}=\frac{\sqrt\chi}{J}\eta_\perp .
\end{equation}
The denominator is positive. The sum of the squares of these
coordinates is one, and the map is a diffeomorphism of the
circle with length Jacobian \(\sqrt\chi/J\). For example,
differentiating the first coordinate in the azimuthal angle and
using the second gives this factor away from its two zeros.
Continuity gives it there as well. Substitution into
\eqref{eq:evenodd-division} yields
\begin{equation}\label{eq:excess}
 n\cdot(X,Y\eta_{\rm old})-q=\frac{\chi}{J}(s-h_0).
\end{equation}
The physical surface element before changing azimuth is
\(SY\dd u\dd\varphi_{\rm old}\). At a fixed plane the first
variation is the integral of normal speed \(\psi\) times the
Dirac distribution of the plane excess against this element.
Equation \eqref{eq:excess} contributes \(J/\chi\) and
\eqref{eq:circle-map} contributes \(\sqrt\chi/J\).
The reference surface element is \(\sin u\dd u\dd\varphi\).
This proves \eqref{eq:Tgamma}. Parity makes the division by
\(\sin u\) in \(Y/\sin u\) removable. Positivity follows from closeness to
the circle. Shifting \(x,u\) by \(\pi\) preserves the quotient
in \eqref{eq:division} and \(H\), as well as \(S\) and
\(Y/\sin u\). It proves the joint sign symmetry.
\end{proof}

\subsection{Estimates for the nonlinear equation}

For clarity, division in \eqref{eq:division} and the analytic
estimates on the section area can be obtained without composition
of functions at complex, moving endpoints. In a fixed small
neighborhood of a zero \(u=x\pm a\) use
\(d=u-x\mp a\). The quotient by \(d\) is
\(\int_0^1\partial_u G(x,x\pm a+td)\dd t\), where \(G\)
is the numerator. For real \(a\) the segment in its second
argument remains in the same strip in \(u\) as \(u\) and
\(x\). The other factors of the denominator have a uniform
lower bound on this neighborhood. On the complement the original
denominator is bounded away from zero. This gives a bound in
supremum norm across a strip gap, then in Wiener norm by the
Fourier estimate above. To control parameter differences, write
\(c(a)=\pm a\) and for two parameters compare their quotients
on a common smaller neighborhood of \(u=x+c(a)\) whenever
\(|a-b|\) is smaller than the fixed neighborhood radius.
The integral expression uses the corresponding \(G_a,G_b\) and
\(c(a),c(b)\). A single extra \(u\)-derivative bounds their
difference divided by \(|a-b|\). Outside the root neighborhoods
use the quotient rule for differences. Pairs of parameters
separated by at least the neighborhood radius are bounded by
the two supremum norms. Division by \(\sin x\) or \(\sin u\)
uses the same argument at fixed zeros. The estimates apply to
the shape derivatives, since the identities \(G_a(x,x\pm a)=0\)
hold identically for nearby meridians, and hence for each such
derivative. Products, square roots and inverses on a fixed
nonvanishing neighborhood have the same estimates by their
convergent analytic series.

We give an explicit integral formula to control \(F_A\) itself.
The physical cap volume \(V_\gamma\) and the boundary cap
integral \(C_\gamma(g)\) are
\begin{align*}
 V_\gamma&=\int_{\partial K_\gamma\cap\{z\cdot n>q\}}
   (z\cdot n-q)(n\cdot N)\dd S,\\
 C_\gamma(g)&=\int_{\partial K_\gamma\cap\{z\cdot n>q\}}g\dd S,\\
 q A_\gamma&=C_\gamma(z\cdot N)-3V_\gamma.
\end{align*}
In the first identity apply the divergence theorem to
\((z\cdot n-q)n\). The planar face gives zero flux.
For the last identity apply it to the field \(z\), whose flux
on the planar face of the cap is \(-qA_\gamma\).
In these formulas the revolved unit normal at a boundary point
is \((N_1,N_2\eta_{\rm old},N_2\eta_{\perp,\rm old})\).
In particular \(z\cdot N=XN_1+YN_2\). Set \(t=s-\xi y\).
The transformed expressions use
\[
 J=e-ot,\qquad
 n\cdot N=n_1N_1+
     \frac{n_2N_2}{\sin x\sin u}\,\frac{et-H^2o}{J}.
\]
The quotient \(n_2N_2/(\sin x\sin u)\) is analytic by parity.
The cap restriction is the fixed spherical cap \(s>h_0\).

Here is a direct bound for the cap integrals on angular strips.
The reference density after the substitution is
\(b_0\sqrt\chi/J\), where \(b_0=SY/\sin u\).
For each real \(s\in[h_0,1]\) the quantities
\(t=s-\xi y\), \(H^2=(1-\xi^2)(1-y^2)\) are bounded
on a fixed pair of complex strips. The denominator \(J\)
is uniformly close to one there. Hence the transformed amplitudes,
including the factor \(\chi(s-h_0)/J\) in \(V_\gamma\),
have double Chebyshev series with coefficient estimates uniform
in \(s\). Their shape derivatives are obtained by the product and
quotient rules. For a term \(g_{pq}(s)T_p(\xi)T_q(y)\) in
such a series, the cap integral is \(T_p(\xi)\) times the
zonal transform of \(T_q(y)\) with kernel
\(1_{[h_0,1]}(s)g_{pq}(s)\). On degree \(l\le q\)
its multiplier is \(2\pi\int_{h_0}^1g_{pq}(s)P_l(s)\dd s\).
Its size is at most \(C\|g_{pq}\|_\infty\). A parameter
difference of the multiplier is bounded by the difference of
the amplitudes and the length of the interval between the two
lower limits times their supremum. The same reasoning for a
fixed spherical section uses the value at \(h_0\), multiplied by
\(2\pi P_l(h_0)\), and a fixed number of derivatives in \(s\)
or \(h_0\) costs a fixed polynomial in \(1+l\).
Converting between Chebyshev and Legendre coefficients costs
only powers of the degrees as established above. Thus the sum
of the transformed integrals on the angular strip has
bounds with only polynomial losses in the strip gap.

As a consequence there exist fixed \(C,P\) such that
\begin{equation}\label{eq:Taylor}
 \|F(z+v)-F(z)-D_zF(z)v\|_{r-\delta}^{\#}
   \le C\delta^{-P}(\|v\|_r^{\#})^2 .
\end{equation}
This holds with the displayed geometric denominators bounded away
from their zeros on the intermediate strips. One can obtain the
estimate by taking the second derivative along \(z+tv\) and
integrating with weight \(1-t\). For the parameter difference,
take the difference of these second derivatives at the two
parameters. The estimate is bounded by the two terms in which
one \(v\) is differenced and by the third shape derivative
times the difference of the base meridians, together with
the translated-function and cap-limit differences above.
The base need only have bounded coefficientwise family norm.
A finite division of the gap \(\delta\) among the estimates
gives a fixed exponent \(P\). The same proof gives a local
increment estimate for \(b_\gamma\) in the double Chebyshev norm.
When estimates are centered at an already controlled tuple of
quotients and other geometric factors, their increments are
bounded by \(C\delta^{-P}\|\Delta\gamma\|_r^{\#}\) on the
smaller strip. For an inverse or square root this follows by
expanding about the old value under the condition
\(\delta^{-P}\|\Delta\gamma\|_r^{\#}\) sufficiently small.
This local form will be used for shrinking strips.

The physical height derivative \(A_h\), at fixed normal,
has the same bounds. Indeed translating the entire body in the
direction \(n\) changes the effective height from \(q\) to
\(q-t\). Its normal speed is \(n\cdot N\), giving
\begin{equation}\label{eq:height-derivative}
 A_h(x)=-\int_{\partial K_\gamma}(n\cdot N)
                   \delta(z\cdot n-q)\dd S .
\end{equation}
The transformed amplitude contains the analytic expression for
\(n\cdot N\) above, evaluated at \(s=h_0\). In particular
\(A_h\) can be computed without taking a derivative in \(a\).

\subsection{Splitting the linearization}

\begin{lemma}\label{lem:approx}
Set \(q_\theta=q'/\theta'\),
\(t_\pm=n^\perp\cdot\gamma_\pm-q_\theta\), and
\(c_q=\theta't_+t_-/L\). For a displacement
\(\delta\gamma=\psi N+w\gamma'\) put
\[
 \zeta_\psi=-\frac{t_-}{L}n\cdot N_+\psi_+
                    +\frac{t_+}{L}n\cdot N_-\psi_- .
\]
After subtracting \(A_h\,D_zF_q\) from the section row,
the derivative is the sum of
\begin{equation}\label{eq:approx}
 \mathcal L_z(\psi,w,\delta h,\delta\nu)
   =\bigl(\zeta_\psi+c_q(T_a-T_{-a})w-\delta h,     \mathcal T_\gamma\psi+A_h\delta h-\delta\nu,     \delta W(\psi)\bigr)
\end{equation}
and the error
\begin{equation}\label{eq:residual-error}
 \left(\frac{F_q'}{\theta'}\delta\theta,             \frac{F_A'-A_hF_q'}{\theta'}\delta\theta,0\right).
\end{equation}
At the circle \(c_q=-\sin a/2\) and
\(\zeta_\psi=\tfrac{\cos a}{2}(T_a+T_{-a})\psi\).
The angle variation satisfies
\(\delta\theta=n\cdot(\delta\gamma_--\delta\gamma_+)/L\).
\end{lemma}

\begin{proof}
The equations \(n\cdot\gamma_\pm=q\) give
\[
 \delta q-q_\theta\delta\theta
      =n\cdot\delta\gamma_\pm+t_\pm\delta\theta,\qquad
 n\cdot\gamma_\pm'=-\theta't_\pm .
\]
Taking the difference of the two equations and using
\(t_+-t_-=L\) gives the formula for \(\delta\theta\).
Eliminating \(\delta\theta\) from their common value gives
\(\delta q-q_\theta\delta\theta=\zeta_\psi+
c_q(T_a-T_{-a})w\). With height and normal varied independently
the section derivative is
\(\mathcal T_\gamma\psi+A_h\delta q+A_\theta\delta\theta\).
Differentiating the section area with respect to \(x\) gives
\(A_\theta=(A_\gamma'-A_hq')/\theta'\).
Subtracting the row \(A_hD_zF_q\) gives the formulas.
The circle has \(\theta'=1\), \(t_\pm=\pm\sin a\),
and \(n\cdot N_\pm=\cos a\), proving the reference values.
\end{proof}
\section{Finite-order diagonal reduction}\label{sec:reduction}

\subsection{Matrices on the Legendre coefficients}

We use the Legendre coefficient model
\[
 \mathcal H P_l=e^{ik_lx},\qquad
 k_l=l+\tfrac12,\qquad De^{ik_lx}=k_le^{ik_lx}.
\]
The index set is initially \(l\ge0\). A periodic multiplier
\(b(x)=\sum_m b_m e^{imx}\) gives the Toeplitz matrix
\((T_b)_{jl}=b_{j-l}\) on this half-lattice. The notation \(T_a\)
with scalar angle \(a\) still denotes translation on
periodic functions. For a matrix \(R\), define
\begin{equation}\label{eq:matrixnorm}
 |R|_{r,s;N}
   =\sup_{l\ge0}(1+l)^N\sum_{j\ge0}
          e^{r|j-l|}(1+|j-l|)^s|R_{jl}|,
 \qquad N\ge0 .
\end{equation}
Finite norm for \(N=0\) implies boundedness on the
Legendre coefficient norm \(\|\cdot\|^L_{r,s}\).
For every \(\delta>0\) with \(r-\delta>0\),
\begin{align}
 |AB|_{r,s;N}&\le |A|_{r,s;0}|B|_{r,s;N},\\
 |BA|_{r-\delta,s;N}
      &\le C_N\delta^{-N}|B|_{r,s;N}|A|_{r,s;0}
      \qquad(0<\delta\le1).
 \label{eq:right-product}
\end{align}
Indeed, in the second product the intermediate column index \(i\)
of \(B\) can be replaced by the input index \(l\) using
\((1+l)/(1+i)\le 1+|l-i|\). Absorb the resulting factor
\((1+|i-l|)^N\) using \(e^{-\delta|i-l|}\).
The first product leaves the input index unchanged. In particular,
\(|\cdot|_{r,s;0}\) is submultiplicative. Each assertion also holds
with the coefficientwise family norm. Throughout this section
the exponents in losses can depend on the chosen finite orders
and on \(s_0\).

\begin{lemma}[Polynomial multiplication and section asymptotics]\label{lem:calculus}
For a polynomial \(B_0\) of degree \(p\), on input indices
\(l\ge p\) the exact multiplication formula is
\begin{equation}\label{eq:exact-multiplication}
 \mathcal H M_{B_0(\cos x)}\mathcal H^{-1}
   =\sum_{j=0}^{p}\binom{-1/2}{j}
      (-iM_{\sin x}D^{-1})^jM_{B_0^{(j)}(\cos x)} .
\end{equation}
Here \(M_b\) means multiplication in the displayed Fourier
representation. Lower columns are handled by the actual
polynomial multiplication matrix on the half-lattice.

For an analytic amplitude \(b(\xi,y)\) with a double Chebyshev
expansion, let \(\mathcal T_b\) be the operator in
\eqref{eq:Tgamma} with amplitude \(b\), and put
\[
 \begin{gathered}
 V_\pm e^{ik_lx}=e^{\pm ik_la} e^{ik_lx},\qquad
 A(a)=\sqrt{2\pi/\sin a},\\
 B_b=A(a)^{-1}\mathcal H\mathcal T_b\mathcal H^{-1}D^{1/2}.
 \end{gathered}
\]
For any fixed \(J\ge2\), this matrix has an expansion
\begin{equation}\label{eq:branch-exp}
 B_b=\sum_{\sigma=\pm1}\sum_{j=0}^{J-1}
             T_{b_{\sigma,j}}D^{-j}V_\sigma+R_J.
\end{equation}
The leading profiles are
\begin{equation}\label{eq:principal}
 b_{\sigma,0}(x)=e^{-\sigma i\pi/4} b(\cos x,\cos(x+\sigma a)).
\end{equation}
Every profile and the remainder, the latter measured with
\(N=J-1\) in \eqref{eq:matrixnorm}, satisfy linear bounds in
the double analytic norm of \(b\) with fixed polynomial strip
losses, including in the coefficientwise family norms.
The same expansion and remainder estimates hold for finite
products involving Toeplitz matrices and fixed nonpositive
powers of \(D\), with the phase in a product kept exact.
\end{lemma}

\begin{proof}
For the algebraic identity, use the usual Gegenbauer polynomials
\(C_l^\lambda\) and write
\(\mathcal H_\lambda C_l^\lambda=e^{i(l+\lambda)x}\).
Off the lower boundary the recurrence in
\cite[Section~18.9]{DLMF} gives
\[
 \mathcal H_\lambda M_{\cos x}\mathcal H_\lambda^{-1}
       =M_{\cos x}-i(\lambda-1)M_{\sin x}D^{-1}.
\]
In fact the coefficients of the upward and downward transfers
are \((k-\lambda+1)/(2k)\) and \((k+\lambda-1)/(2k)\)
with \(k=l+\lambda\).
For positive integers \(m\), use
\[
 (C_l^m)'=2m C_{l-1}^{m+1},\qquad
 C_l^m=\frac{m}{l+m}(C_l^{m+1}-C_{l-2}^{m+1}).
\]
These are the derivative and parameter change identities in
\cite[Section~18.9]{DLMF}. For \(l\ge1\),
converting differentiation in the polynomial variable by
\(\mathcal H_{m+1}\) gives \(2m\mathcal H_m\).
The second identity gives
\(\mathcal H_{m+1}\mathcal H_m^{-1}=2imM_{\sin x}D^{-1}\).
Write \(A_B^m=\mathcal H_m M_B\mathcal H_m^{-1}\).
Apply the product rule to the derivative of \(Bf\) and these
two conversion formulas to get, for sufficiently high inputs,
\[
 A_B^{m+1}=A_B^m-iM_{\sin x}D^{-1} A_{B'}^m .
\]
At \(m=1\) the matrix for multiplication by the coordinate is
ordinary Toeplitz multiplication away from the lower boundary,
so the same holds for a polynomial on sufficiently high inputs.
Induction with Pascal's identity gives the right side of
\eqref{eq:exact-multiplication} with \(\binom{m-1}{j}\).
For each transfer, both sides are polynomials in \(\lambda-1\)
with coefficients rational in \(k\), by the displayed
three-term matrix and the finite formula on the right. At any
fixed positive integer \(\lambda\), equality holds for infinitely
many \(k\), so the rational functions agree. Equality at all
positive integers \(\lambda\) identifies their polynomial
coefficients. At \(\lambda=1/2\) the three-term matrix applies
on every path from \(l\ge p\), since the path has length at most
\(p\). This gives the exact identity there and
\(C_l^{1/2}=P_l\).

We detail the estimates needed to use this identity for analytic
amplitudes. For the Chebyshev polynomial \(T_p\), the Markov
inequality on \([-1,1]\), applied repeatedly, gives
\(\|T_p^{(j)}\|_\infty\le p^{2j}\) for \(j\ge1\).
The Fourier sum of \(T_p^{(j)}(\cos x)\) is bounded by
\((2p+1)p^{2j}\) and has bandwidth at most \(p-j\).
For \(p\le c\sqrt{k_l}\) with a sufficiently small constant
\(c>0\), every frequency in \eqref{eq:exact-multiplication}
is at least \(k_l/2\). In the column sum with the weights of
\eqref{eq:matrixnorm} at \(N=0\), the terms with \(j\ge J\)
are bounded by
\begin{equation}\label{eq:markov-tail}
 C_J e^{rp}(1+p)^{s+1} k_l^{-J}(1+p)^{2J}.
\end{equation}
Indeed the absolute value of \(\binom{-1/2}{j}\) is at most one,
and the remaining geometric series has ratio at most
\(2p^2/k_l\le 1/2\). For the terms \(j<J\), expand every
denominator \((k_l+\nu)^{-1}\), \(|\nu|\le p\), in inverse
powers of \(k_l\). Taylor's formula on \(|\nu/k_l|\le1/2\)
gives a remainder with the same type of bound as
\eqref{eq:markov-tail}, with a possibly larger fixed power of
\(1+p\). Every new coefficient is a finite sum of weighted
Fourier convolutions, where powers of \(\nu\) cost finitely
many derivatives.

For large transfers we use the exact multiplication matrix.
Orthogonality and \(\|T_p\|_\infty\le1\) give
\[
 |[T_pP_l]_j|
    \le \left(\frac{2j+1}{2l+1}\right)^{1/2},
 \qquad [T_pP_l]_j=0\ \text{if }|j-l|>p .
\]
The lower-bandwidth bound follows by moving \(T_p\) to the
other side of the inner product. Thus the column sum has a
polynomial bound in \(1+p\), times \(e^{rp}\), uniformly in
\(l\). A truncated multiplication matrix has the same type of
bound, using \(k_l\ge1/2\). If \(p>c\sqrt{k_l}\), then
\(k_l^N\le C_N(1+p)^{2N}\) for any fixed \(N\).
After a strip gap \(\delta\), all the additional powers are
absorbed using
\(\sup_{p\ge0}e^{-\delta p}(1+p)^d\le C_d\delta^{-d}\).
In particular the columns where a projected product meets the
lower boundary are controlled by this estimate.

For the middle factor of the section matrix, the Legendre
asymptotics in \cite[Section~18.15(iii), (18.15.12)--(18.15.13)]{DLMF}
give, for \(k=l+1/2\),
\begin{equation}\label{eq:legendre-asym}
 d_l^*(a):=A(a)^{-1}2\pi k^{1/2}P_l(\cos a)
  =\sum_{\sigma=\pm1} e^{\sigma ika}
       \sum_{j=0}^{J-1}p_{\sigma,j}(a)k^{-j}
    +r_J(k,a).
\end{equation}
Here \(p_{\sigma,0}=e^{-\sigma i\pi/4}\) and
\(p_{-,j}=\overline{p_{+,j}}\). The remainder
satisfies \(|r_J|\le C_J k^{-J}\) and
\(|\partial_a r_J|\le C_J k^{1-J}\) uniformly on a fixed compact
interval about \(a_*\). For the expansion, in the \(m\)-th term
of the cited formula write
\[
 (-1)^l\binom{m-1/2}{l}
       =\frac{\Gamma(l+1/2-m)}
              {\Gamma(1/2-m)\Gamma(l+1)}.
\]
The fixed-shift Stirling expansion \cite[Section~5.11(iii)]{DLMF}
of the ratio has leading power \(l^{-m-1/2}\).
The factor \((-1)^l\) cancels that of the
cosine in (18.15.13), leaving phases \(\pm k_l a\) and smooth
coefficients. Expanding the powers of \(l=k_l-1/2\) gives
\eqref{eq:legendre-asym}. To obtain the derivative statement from
the undifferentiated expansion, one can first use one additional
order at \(l\) and \(l-1\) in
\[
 \frac{\dd}{\dd a}P_l(\cos a)
     =\frac{l}{\sin a}\bigl(\cos a,P_l(\cos a)-P_{l-1}(\cos a)\bigr).
\]
There is also a direct remainder argument. Denote the finite
expansion in \eqref{eq:legendre-asym} by \(F_J\).
The recurrence for the derivative gives an expansion for
\((d_l^*)'-F_J'\) with error \(O(k^{1-J})\), whose possible
terms of larger size are finite sums of smooth coefficients times
\(k^p e^{\sigma ika}\). Integrate this difference on
\([a,a+b/k]\) for a fixed \(0<b<\pi\).
The integral is \(O(k^{-J})\) because \(d_l^*-F_J=O(k^{-J})\)
at both ends. For the highest possible power \(p>1-J\), the
leading terms in the integral are \(k^{p-1}e^{\sigma ika}\)
times their coefficients and
\((e^{\sigma ib}-1)/(\sigma i)\). Use two different choices
of \(b\) in \((0,\pi)\) to obtain an invertible two-by-two matrix.
Letting \(k\to\infty\) forces both coefficients
to vanish. Continuing in decreasing powers proves the
derivative estimate on an interior compact interval. The
leading factor \(A(a)\) follows from the cosine term of the
standard expansion.

For an amplitude term \(b_{pq}T_p(\xi)T_q(y)\) the exact
operator is
\[
                         b_{pq}M_{T_p} S_{\cos a}M_{T_q}.
\]
With \(p+q\le c\sqrt{k_l}\), insert the multiplication
expansions on both sides of \eqref{eq:legendre-asym}.
If the right multiplication transfers by \(\nu\), the
phase is exactly \(e^{\sigma i(k_l+\nu)a}\), and the power
normalization includes \((k_l/(k_l+\nu))^{1/2}\).
Expand this ratio and all the inverse powers of \(k_l+\nu\)
in powers of \(k_l^{-1}\). The resulting leading right
multiplier is \(T_q(\cos(x+\sigma a))\). The nonleading
terms and their remainders are bounded by
the appropriate power of \(k_l^{-1}\) times the weight
\(e^{r(p+q)}(1+p+q)^d\). Differencing an external phase costs at most
one power of \(k_l+|\nu|\). All profile differences have
polynomial transfer bounds. If \(p+q>c\sqrt{k_l}\), use the
exact multiplication bounds, the bounded normalized diagonal
\(d_l^*\), and
\((k_l/(k_l+\nu))^{1/2}\le C(1+p+q)^{1/2}\).
Here one may trade \(k_l^N\) for \(C_N(1+p+q)^{2N}\).
The same estimate applies to each truncated term.
Summing against the double Chebyshev coefficients with one
strip gap gives \eqref{eq:branch-exp} and \eqref{eq:principal},
with \(N=J-1\) covering the loss of one input power in
the family norms.

For use in the finite recursion, the composition estimate can
also be seen directly from one matrix entry. For a product
\((T_bD^{-j}V_\sigma)(T_cD^{-m}V_\kappa)\), allow
\(V_0=I\). The contribution of transfers \(\nu\) on the
right and \(\mu\) on the left to column \(l\) has coefficient
\begin{equation}\label{eq:compose}
 b_\mu c_\nu (k_l+\nu)^{-j} k_l^{-m}
             e^{i\sigma\nu a}e^{i(\sigma+\kappa)k_la}.
\end{equation}
It is present when the intermediate and final indices
belong to the half-lattice. For \(|\nu|<k_l/2\), expand only
\((1+\nu/k_l)^{-j}\). This gives the convolution profiles,
including differentiations from powers of \(\nu\).
The remainder is bounded by a fixed transfer moment times
the first omitted inverse power of \(k_l\).
When \(|\nu|\ge k_l/2\), analyticity absorbs the input powers
in the same way as above. Any omitted intermediate index
has \(|\nu|\ge k_l/2\) except for bounded \(l\). The
corresponding bound covers both cases.
For terms with an existing matrix remainder, use
\eqref{eq:right-product}. The proofs for family differences
use \(|e^{i\sigma\nu a}-e^{i\sigma\nu b}|\le |\nu||a-b|\)
and the corresponding inequality with \(k_l\), using one
order in the remainder. This proves the composition assertion
and gives polynomial loss estimates for differences in each input.
\end{proof}

\subsection{Balancing the phases and removing the off-diagonal terms}

Let \(\mathcal G_h\subset I_\tau\) be the closed set where
\begin{equation}\label{eq:homogeneous}
 |2\sin(ma)|\ge\gamma_0(1+|m|)^{-\tau_h}
 \qquad(0\ne m\in2\mathbb Z)
\end{equation}
with \(\tau_h>\tau_*+1\) and sufficiently small fixed
\(\gamma_0>0\). The operator \(T_a-T_{-a}\) on mean-zero,
\(\pi\)-periodic functions has multiplier \(2i\sin(ma)\).
Its inverse costs a fixed number of powers of \(1+|m|\). Its
parameter differences cost at most \(C(1+|m|)^{2\tau_h+1}\),
using the product of the two lower bounds for the denominators.
We use the inverse between the opposite reflection parities
whenever the data have a given parity.

\begin{proposition}[Finite reduction]\label{prop:normalform}
For \(a\in\mathcal G_h\) and \(b=b_\gamma\) near the
reference amplitude of Lemma~\ref{lem:fixed-cut}, there are
invertible order-zero matrices \(T_w,T_{1/e},Q,E\), each close
to \(I\), a real diagonal \(\mathcal D\) and a matrix \(R\)
such that
\begin{equation}\label{eq:normalform}
 T_{1/e}\,B_b\,T_w Q=E\mathcal D+R .
\end{equation}
They preserve the real, even Legendre coefficient sequences.
At \(\gamma=e_r\), these four matrices are \(I\),
\(R=0\), and the diagonal entries are \(d_l^*(a)\)
from \eqref{eq:legendre-asym}. On a smaller strip \(R\)
has finite norm in \eqref{eq:matrixnorm} with \(N=8\).

The construction uses a fixed number of operations on the
coefficients. Starting with bounded old reduction data on
a strip of width \(r\), a meridian increment of norm
\(\eta\) there changes the data by at most
\(C\delta^{-P}\eta\) on width \(r-\delta\), provided
\(\delta^{-P}\eta\) is small and the old data satisfy the
nonvanishing margins. The data include all finite profiles,
the matrices in \eqref{eq:normalform}, and the order-eight
remainder. These bounds hold for \(\#\) norms. For all
sufficiently large \(l\) the entries have the exact form
\begin{equation}\label{eq:branches}
 d_l=e^{ik_la}M_+(k_l,a)+e^{-ik_la}M_-(k_l,a),
 \qquad M_- =\overline{M_+}.
\end{equation}
The same increment bound holds for
\(\sup_{k} k|\Delta M_+(k,a)|_G^\#\).
\end{proposition}

\begin{proof}
Put \(\beta_\sigma(x)=b(\cos x,\cos(x+\sigma a))\).
By Lemma~\ref{lem:fixed-cut} these functions are positive
on the real line, \(\pi\)-periodic, and
\(\beta_-(x)=\beta_+(-x)\).
Solve
\[
 \begin{gathered}
 (T_a-T_{-a})v=\log\beta_- -\log\beta_+,\qquad \av v=0,\\
 w=\exp(v),\qquad e=\beta_+T_aw=\beta_-T_{-a}w .
 \end{gathered}
\]
The right side is odd, so \(v\) is even. Uniqueness, reality
and the reflection relation show that \(w,e\) are real and
even. They are close to one on a smaller strip, where their
Toeplitz matrices and \(T_{1/e}\) are invertible by a
Neumann series. The leading profiles of
\(C_b=T_{1/e}B_b T_w\) are therefore the constants
\(c_\pm=e^{\mp i\pi/4}\). This follows from the order-zero
case of \eqref{eq:compose}. At the reference amplitude
\(b=1\), \(C_b\) is the exact diagonal \(d_l^*\).

We perform the recursion through degree \(J-1\) in
\(D^{-1}\), where \(J=16\) suffices. At step \(j\ge1\) write
\(Q_{<j}=I+\sum_{1\le m<j}T_{q_m}D^{-m}\) and
\(E_{<j}=I+\sum_{1\le m<j}T_{e_m}D^{-m}\).
Let \(D_{<j}\) have branches
\(c_\sigma(1+\sum_{1\le m<j}m_{\sigma,m}k^{-m})\)
with the phases \(V_\sigma\).
The residual at the first untreated order of
\(C_bQ_{<j}-E_{<j}D_{<j}\) has profiles
\(c_\sigma F_{\sigma,j}(x)\).
Adding \(T_{q_j}D^{-j}\) and \(T_{e_j}D^{-j}\) in the
two factors and \(c_\sigma m_{\sigma,j}k^{-j}\) in the
diagonal branch changes those profiles to
\[
 c_\sigma\bigl(F_{\sigma,j}+T_{\sigma a}q_j
                                 -e_j-m_{\sigma,j}\bigr).
\]
This follows from \eqref{eq:compose} at leading order of the
new terms. Products of new terms with already nonconstant
inverse powers enter at orders \(>j\).
Set
\begin{align*}
 m_{\sigma,j}&=\av F_{\sigma,j}, \qquad \av q_j=0,\\
 (T_a-T_{-a})q_j
    &=-F_{+,j}+F_{-,j}+\av(F_{+,j}-F_{-,j}),\\
 e_j&=F_{+,j}+T_aq_j-m_{+,j}.
\end{align*}
These equations cancel the profiles at order \(j\) in both
branches. At the circle \(q_j=e_j=0\) for all \(j\), and
\(c_\sigma m_{\sigma,j}^*=p_{\sigma,j}\).

For the exact diagonal retain the spherical eigenvalue and add
only the changes computed in the recursion:
\begin{equation}\label{eq:exact-d}
 d_l=d_l^*+
  \sum_{\sigma=\pm1}c_\sigma e^{\sigma ik_la}
          \sum_{j=1}^{J-1}(m_{\sigma,j}-m_{\sigma,j}^*)k_l^{-j}.
\end{equation}
This definition applies to all \(l\), including the low modes.
For large \(k_l\), split the real reference remainder
\(r_J(k_l,a)\) of \eqref{eq:legendre-asym} by assigning
\(r_J(k_l,a)e^{-ik_la}/2\) and its conjugate to the two
branches. This gives \eqref{eq:branches}, with reference
positive branch
\(M_+^*=e^{-i\pi/4}+O(k^{-1})\) and
\(\partial_a M_+^*=O(k^{-1})\).
The new branch terms begin at \(k^{-1}\).
Reality here is conjugation of the coefficients at the same
transfer: \(F_{-,j,\nu}=\overline{F_{+,j,\nu}}\).
This relation is preserved by \eqref{eq:compose}, with
the real initial matrix and the two opposite phases.
The difference in the equation for \(q_j\) is purely
imaginary at each nonzero transfer and division uses
\(2i\sin(\nu a)\). Thus the coefficients of \(q_j\) are real
and the two formulas for \(e_j\) give conjugate coefficients,
so that its coefficients are real too. The joint sign symmetry
of \(b\) implies that only even transfers occur. In particular
the inversion at every step uses exactly \eqref{eq:homogeneous}.

Define \(R\) by \eqref{eq:normalform}. The canceled
coefficients and Lemma~\ref{lem:calculus} give the
order-eight bound, including the low columns. To see the
local difference estimate, expand the logs and exponentials
about the old bounded profiles using the algebra inequality.
Apply the homogeneous inverse once to their increment.
For each following recursion the coefficient operations are
the finite convolutions of \eqref{eq:compose}, derivatives,
translations and the homogeneous inverse. A difference in
a product is a sum of products with one differenced factor.
Apply the strip estimates to these factors, using the old
norms and the smallness condition for the increments. For
the matrix remainders, use the actual remainders in the
high- and low-transfer estimates of Lemma~\ref{lem:calculus}.
Each is multilinear in its profiles before taking the norms.
This also controls the change in \(R\) after cancellation:
one subtracts the retained coefficients before estimating the
difference so that the first omitted input power is retained.
The change introduced by replacing the truncated reference
diagonal with the exact one is \(E\) times a diagonal remainder
of order at least \(J-1\) in the family norm. The first inequality
in \eqref{eq:right-product} preserves that order. Finite initial columns are estimated by the
same polynomial bounds on matrix entries. Taking the same
fraction of the gap for each of the finitely many operations
gives one fixed exponent \(P\).
All profiles, the exact diagonal and the remainders are defined
by coefficient formulas independent of the strip used for
estimation. This is why the increment estimate can be centered
at old data when the width is decreased.
\end{proof}

If the perturbative data of Proposition~\ref{prop:normalform}
are \(O^{\#}(\tau)\), then for all sufficiently large \(l\),
\begin{equation}\label{eq:phase}
 \begin{gathered}
 d_l=2A_l\cos(k_la+\phi_l),\qquad 0<c\le A_l\le C,\\
 \Lip_G\phi_l\le C/k_l,\qquad \sup_G|d_l-d_l^*|\le C\tau/k_l.
 \end{gathered}
\end{equation}
Indeed take \(A_l=|M_+|\) and the argument near \(-\pi/4\),
using the bounds for \(M_+^*\) and
\(k_l|M_+-M_+^*|_G^\#\). The phase estimate does not
require differentiating the family away from \(G\).
It follows that \(\Lip_G d_l\le C(1+l)\). The finitely many
lower modes satisfy this last bound by \eqref{eq:exact-d}.

\section{The inverse of the linearized equations}\label{sec:inverse}

\subsection{Eliminating the two low modes}

Let \(S_\gamma g\) denote the normal component \(\psi\) of the
solution of the augmented problem
\begin{equation}\label{eq:augmented}
 \mathcal T_\gamma\psi-c-\eta P_2=g,\qquad
 \delta W(\psi)=0,\qquad [\psi]_2=0.
\end{equation}
The constants \(c,\eta\) are auxiliary unknowns. We first reduce
this equation algebraically, then give conditions for inversion.

\begin{lemma}\label{lem:schur}
The restriction of \eqref{eq:augmented} to the even Legendre
coefficients reduces, for indices \(l\ne0,2\), to
\[
 (\mathcal D_H+\widehat R)u_H=\widetilde g .
\]
On a smaller strip \(\widehat R\) has order \(-8\) in
\eqref{eq:matrixnorm}, vanishes at the circle, and obeys
the local increment estimate of Proposition~\ref{prop:normalform}.
The source and recovery maps have fixed polynomial strip losses.
\end{lemma}

\begin{proof}
Set
\begin{equation}\label{eq:recovery}
 \psi=\mathcal H^{-1}D^{1/2}T_w Q u .
\end{equation}
Apply \(E^{-1}T_{1/e}\mathcal H/A(a)\) to the equation in
\eqref{eq:augmented} to obtain
\[
 (\mathcal D+R_1)u-\mathcal B\lambda=g_1,\qquad
 \mathcal L u=0,\qquad R_1=E^{-1}R,\quad\lambda=(c,\eta).
\]
Here \(g_1\) is the transformed source, \(\mathcal B\) has
the transformed columns \(1,P_2\), and \(\mathcal L\) has the
two constraints after \eqref{eq:recovery}.
Let \(P\) be the projection onto \(l=0,2\) and \(H=I-P\).
At the circle the constraint rows are
\(4\pi k_0^{1/2}u_0\) and \(k_2^{1/2}u_2\), and the target
columns are nonzero multiples of the corresponding coordinate
vectors. Hence \(\mathcal L_P\) and \(\mathcal B_P\) stay
invertible. In this block notation a subscript \(P\) or \(H\)
means restriction of the source for \(\mathcal L\), projection
of the target for \(\mathcal B\), and the indicated restriction
to a diagonal block for \(\mathcal D\).
Solve the constraints for \(u_P=T u_H\) and the low output for
\(\lambda=Uu_H-\mathcal B_P^{-1}g_{1,P}\), where
\[
 T=-\mathcal L_P^{-1}\mathcal L_H,\qquad
 U=\mathcal B_P^{-1}
        \bigl((\mathcal D_P+PR_1P)T+PR_1H\bigr).
\]
The high equation becomes the asserted equation with
\begin{equation}\label{eq:schur}
 \widehat R=HR_1H+HR_1PT-\mathcal B_H U,\qquad
 \widetilde g=g_{1,H}-\mathcal B_H\mathcal B_P^{-1}g_{1,P}.
\end{equation}
These identities use only inversions of two-by-two matrices.

We verify the decay needed for the finite-rank products.
For the volume row, the analytic test function in the
spherical inner product is \(SY/\sin u\). For the degree-two
constraint it is a constant multiple of \(P_2\).
If an analytic test has Legendre coefficients \(b_l\), its
pairings against \(P_l\) are proportional to \(b_l/(2l+1)\).
Thus the rows before \eqref{eq:recovery} have exponential decay.
The factor \(D^{1/2}\) costs just a half power of the index.
Multiplying a row by an order-zero matrix with transfer
weight \(e^{r|i-l|}\) preserves its exponential decay on a
smaller strip by \(l\le i+|i-l|\). Indeed a row with
\(\sup_i e^{ri}|b_i|<\infty\) composed with such a matrix
has \(l\)-th coefficient bounded by
\(\sup_i e^{ri}|b_i|\,e^{-rl}|A|_{r,0;0}\).
The row of \(R_1\) at any fixed output index satisfies the
same estimate by \eqref{eq:matrixnorm}.
The columns of \(\mathcal B\) have exponential decay by
boundedness of the order-zero maps on the coefficient space.
Products of these rows and columns have arbitrary fixed
negative order after a strip gap: use
\(e^{(r-\delta)|j-l|}\le e^{(r-\delta)(j+l)}\) and absorb each
needed polynomial in \(l\) or \(j\) in the remaining factors.
These estimates also hold in family norms and for differences.
At the circle \(R_1=0\), \(T=0\) and \(\mathcal B_H=0\).
Taking differences in the displayed formulas proves the
claimed increment bound. Source and recovery have only the
basis-change and fixed derivative losses already described.
\end{proof}

\begin{proposition}\label{prop:normal-inverse}
Suppose the perturbative data of Proposition~\ref{prop:normalform}
and the norm of \(\widehat R\) of order \(-8\), on a working
strip, are bounded by \(C_0\tau\) in the family norms.
There is a constant \(M\), depending on \(C_0\), such that
on closed parameter sets satisfying
\begin{equation}\label{eq:normal-divisors}
 |d_l(a)|\ge M\tau(1+l)^{-2}
  \qquad(l\ge4,\ l\text{ even})
\end{equation}
the solution of \eqref{eq:augmented} is unique on smaller
strips. Its inverse has norm at most \(C\tau^{-P}\delta^{-P}\)
across a strip gap \(\delta\).
Across any fixed positive gap, uniformly for the indicated
families,
\begin{equation}\label{eq:smallinverse}
 \tau\|S_\gamma\|^\#\longrightarrow0\qquad(\tau\downarrow0).
\end{equation}
The two equalities \(S_\gamma1=S_\gamma P_2=0\) hold exactly.
\end{proposition}

\begin{proof}
The inverse diagonal satisfies the coefficient estimates
\[
 \sup_G|d_l^{-1}|\le\frac{(1+l)^2}{M\tau},\qquad
 \tau\Lip_G(d_l^{-1})
       \le\frac{C(1+l)^5}{M^2\tau}.
\]
The second bound uses the quotient identity for the difference of
two inverses and \(\Lip_G d_l\le C(1+l)\). In the product
\(\widehat R\mathcal D_H^{-1}\) each inverse diagonal entry
multiplies its own input column of \(\widehat R\).
The latter contributes \(C_0\tau(1+l)^{-8}\), also for
the family norm. Hence
\[
 |\widehat R\mathcal D_H^{-1}|_{r,s_0;0}^{\#}
         \le C_1/M+C_2/M^2<\tfrac12
\]
with \(M\) large. The inverse is the exact product
\[
 \mathcal D_H^{-1}(I+\widehat R\mathcal D_H^{-1})^{-1}.
\]
The Neumann series for the second factor is bounded on the
working strip. The left factor uses a strip gap to absorb the
input powers. This gives existence and the claimed bounds
after the source and recovery maps of Lemma~\ref{lem:schur}.
For uniqueness, an analytic solution of the homogeneous
high equation can be restricted to a positive working strip.
Applying \(\mathcal D_H\) to it gives a vector in the kernel of
the invertible Neumann factor. This vector vanishes, and
the nonzero diagonal entries force the solution to vanish.

For fixed \(l\ge4\) even, Lemma~\ref{lem:isolation} gives
\(d_l^*(a_*)\ne0\). The exact formula \eqref{eq:exact-d}
and the perturbative bounds give \(d_l\to d_l^*(a_*)\)
uniformly over the families under consideration. The Lipschitz
constant is bounded for each fixed \(l\).
Therefore \(\tau|d_l^{-1}|^\#\to0\) for each such index.
After inserting the exponential of a fixed strip gap, the
polynomial bounds above give a uniform tail tending to zero.
This proves \eqref{eq:smallinverse}, since the Neumann factor
and the source and recovery maps have uniform bounds across
fixed inner gaps. Finally, for \(g=1\) or \(g=P_2\), taking
\(\psi=0\) and choosing the auxiliary constants solves
\eqref{eq:augmented}. Uniqueness gives the claimed annihilation.
\end{proof}

\subsection{The two scalar equations}

We consider meridians in the first-order regime
\begin{equation}\label{eq:wedge}
 \gamma=e_r+\varepsilon(fe_r+w_1 e_\theta)+O^\#(\tau^2),
 \qquad a-a_*=a_1\varepsilon+O^\#(\tau^2),\qquad
          c\tau\le\varepsilon\le C\tau,
\end{equation}
where \(|\varepsilon|^\#\le C\tau\).
We require the bounds on a fixed positive inner strip.
With the first-order calculation for the chord distance,
\eqref{eq:wedge} implies
\begin{equation}\label{eq:q-drift}
 q(x)=h_*+h_1\varepsilon+O^\#(\tau^2),
 \qquad \theta(x)=x+O^\#(\tau)
\end{equation}
on a smaller fixed strip.

\begin{proposition}\label{prop:fullinverse}
Under the conditions of Proposition~\ref{prop:normal-inverse}
and \eqref{eq:wedge}, the operator \(\mathcal L_z\) in
\eqref{eq:approx} admits a right inverse with norm at most
\(C\tau^{-P}\delta^{-P}\) across a strip gap \(\delta\).
The constants are uniform when the working widths decrease
to a fixed positive limit.
\end{proposition}

\begin{proof}
Write \(\mathsf V\psi=\delta W(\psi)\). Let
\[
 \begin{gathered}
 v_0=(\mathsf V1)^{-1},\qquad v_2=f-(\mathsf V f)v_0,\\
 p_j=v_j-S_\gamma\mathcal T_\gamma v_j\quad(j=0,2),
 \qquad p_h=-S_\gamma A_h.
 \end{gathered}
\]
The augmented conditions imply
\[
 \mathsf V p_0=1,\quad [p_0]_2=0,\qquad
 \mathsf V p_2=0,\quad[p_2]_2=1,\qquad
 \mathsf V p_h=0,\quad[p_h]_2=0.
\]
For a source \((g_q,g_A,g_W)\), set
\(\psi_b=g_Wp_0+S_\gamma g_A\) and seek
\(\psi=\psi_b+\alpha p_2+\delta h\,p_h\).
This solves the volume equation, and
\(\mathcal T_\gamma\psi+A_h\delta h-g_A\) belongs to
\(\operatorname{span}(1,f)\) by \eqref{eq:augmented}.
Its degree-two coefficient must be zero, and its constant
coefficient will be \(\delta\nu\).

For the first row of \(\mathcal L_z\), divide by the
nonvanishing even coefficient \(c_q\).
The right side of the resulting difference equation for \(w\)
must have angular mean zero. Define
\[
 \Lambda_\gamma\psi=
   \frac{\av(\zeta_\psi/c_q)}{\av(1/c_q)},\qquad
 g_q^0=\frac{\av(g_q/c_q)}{\av(1/c_q)} .
\]
The denominator stays away from zero by the circle value
\(c_q=-\sin a/2\). Thus the two equations in \(\alpha\)
and \(\delta h\) have coefficient matrix
\begin{equation}\label{eq:exact-critical}
 \begin{pmatrix}
 [\mathcal T_\gamma p_2]_2 & [A_h+\mathcal T_\gamma p_h]_2\\
 \Lambda_\gamma p_2 & \Lambda_\gamma p_h-1
 \end{pmatrix}
\end{equation}
and right side
\(\bigl([g_A-\mathcal T_\gamma\psi_b]_2,            g_q^0-\Lambda_\gamma\psi_b\bigr)\).
The circle limit of \(\Lambda_\gamma\) is
\(\Lambda_*\psi=h_*\av\psi\).

We now compute the leading terms. The bounds for the section
operator give
\(\mathcal T_\gamma=S_{h_*}+O^\#(\tau)\) across fixed gaps,
by \eqref{eq:Tgamma} and the change of height from
\(h_*\) to \(\cos a\) in the reference transform.
Since \(v_2=f+O^\#(\tau)\) and \(S_{h_*}f=0\),
\(\mathcal T_\gamma v_2=O^\#(\tau)\). Equation
\eqref{eq:smallinverse} gives \(p_2=f+o^\#(1)\).
With \eqref{eq:q-drift}, the radial first variation of the
physical height derivative gives
\begin{equation}\label{eq:Ah-first}
 A_h=\text{constant in }x+\varepsilon s_2'(h_*) f
                                  +O^\#(\tau^2).
\end{equation}
For example, at a reference sphere the height derivative is
\(-2\pi q\). The radial variation is \(S'_{h_*}f\) and the
first change in the chord distance is constant in \(x\).
Moving the normal by \(O^\#(\tau)\) changes the first-order
radial contribution only at order two. To justify the expansions
in the family norm, compare the actual meridian and angle with
their first-order polynomial expressions from \eqref{eq:wedge}
on fixed inner strips. The shape and parameter estimates of
Section~\ref{sec:chords} bound the differences by
\(O^\#(\tau^2)\). On the polynomial expressions ordinary
Taylor expansion computes the displayed first derivative.
The two exact annihilation identities and
\eqref{eq:smallinverse} now give \(p_h=o^\#(\tau)\).

For the remaining coefficient, a normal displacement \(f\)
in meridian label coordinates gives, at fixed physical polar
angle, radial displacement
\[
 f-\varepsilon w_1 f'+O^\#(\tau^2).
\]
Indeed the old label corresponding to a fixed polar angle
\(x\) is \(x-\varepsilon w_1(x)+O^\#(\tau^2)\), and the
radial direction has dot product \(1+O^\#(\tau^2)\) with
the physical exterior normal. The radial displacement is the
normal displacement divided by this dot product.
Use \eqref{eq:second-var} and \eqref{eq:q-drift} in the
fixed-plane shape derivative. To first order it is
\[
 \mathcal T_\gamma f
  =\varepsilon\bigl((S_{h_*}-h_*S'_{h_*})(f^2)
       +h_1 S'_{h_*}f-S_{h_*}(w_1f')\bigr)+O^\#(\tau^2).
\]
The output-coordinate variation at order zero differentiates
\(S_{h_*}f=0\) and hence contributes zero.
The projection \([S_{h_*}g]_2\) is zero for every \(g\).
Using \([f^2]_2=2/7\) and \(h_1=h_*/7\) gives
\[
 [\mathcal T_\gamma f]_2
       =-\varepsilon h_1 s_2'(h_*)+O^\#(\tau^2).
\]
In the first column of \eqref{eq:exact-critical}, replacing
\(f\) by \(p_2\) changes this coefficient by \(o^\#(\tau)\)
because its reference projection vanishes and
\(\mathcal T_\gamma-S_{h_*}=O^\#(\tau)\).
The term \([\mathcal T_\gamma p_h]_2\) is \(o^\#(\tau)\)
as well. This proves
\begin{equation}\label{eq:critical}
 \begin{pmatrix}
 -\varepsilon h_1s_2'(h_*)+o^\#(\tau) &
       \varepsilon s_2'(h_*)+o^\#(\tau)\\
 h_*\mu+o^\#(1)& -1+o^\#(1)
 \end{pmatrix}.
\end{equation}
Its determinant is
\(-\varepsilon s_2'(h_*) (h_*\mu-h_1)+o^\#(\tau)
 =-3\pi\varepsilon/14+o^\#(\tau)\).
Its absolute value is bounded below by \(c\tau\).
The inverse matrix thus has a polynomial bound in
\(\tau^{-1}\), also for the family norm by the quotient
formula for its determinant.

Solve this matrix equation, choose the constant section output
as \(\delta\nu\), and solve
\[
 (T_a-T_{-a})w=(g_q-\zeta_\psi+\delta h)/c_q.
\]
The right side is even with zero mean. Indeed reflection in
\(x\) interchanges the two endpoints, reverses the signs of
\(t_+\) and \(t_-\), and leaves \(c_q\) and \(\zeta_\psi\)
even. All these functions are \(\pi\)-periodic by their
central parity. The homogeneous divisor condition gives an
odd solution with fixed strip losses. Reconstruction by
\(\delta\gamma=\psi N+w\gamma'\) uses the same analytic bounds.

For the expansions in \eqref{eq:critical}, take a finite
sequence of fixed strips strictly below the limiting working
width. They are used only to estimate the scalar entries and
their inverses. To construct the functions \(\psi,w\) from
the sources at a given Newton step, the same formulas use
the variable strip gap of that step. This gives uniform
constants without a cumulative fixed loss.
\end{proof}

\section{Parameter exclusion and Newton convergence}\label{sec:iteration}

\subsection{Measure of the excluded parameters}

\begin{lemma}\label{lem:measure}
The homogeneous conditions \eqref{eq:homogeneous}
exclude a subset of \(I_\tau\) of measure \(o(\tau)\).
For a diagonal satisfying \eqref{eq:phase} on a closed subset
\(G\subset I_\tau\) and a sufficiently large index \(l\), one has
\begin{equation}\label{eq:one-measure}
 \bigl|\{a\in G:|d_l(a)|<\Gamma(1+l)^{-2}\}\bigr|
     \le C\Gamma(\tau+k_l^{-1})(1+l)^{-2}
\end{equation}
whenever \(\Gamma(1+l)^{-2}\) is sufficiently small.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:isolation},
\(|2\sin(ma_*)|\ge2\gamma_*(1+|m|)^{-\tau_*}\).
For \(a\in I_\tau\) the left side changes by at most
\(4|m|\tau\). Taking a sufficiently small constant in
\(J_\tau\asymp\tau^{-1/(\tau_*+1)}\) and
\(\gamma_0\le\gamma_*\) makes every \(m\le J_\tau\) safe.
For a single higher positive \(m\), the interval \(I_\tau\)
meets at most \(C(m\tau+1)\) zero neighborhoods. Each has
length at most \(C\gamma_0 m^{-1}(1+m)^{-\tau_h}\).
Summing gives
\[
 |I_\tau\setminus\mathcal G_h|
 \le C\gamma_0(\tau J_\tau^{1-\tau_h}+J_\tau^{-\tau_h})
       =o(\tau),
\]
since \(\tau_h>\tau_*+1\).

For the second assertion extend the real \(\phi_l\) linearly
across complementary intervals of \(G\), and constantly to the
endpoints of \(I_\tau\) if needed. The Lipschitz constant is
still at most \(C/k_l\).
Thus \(k_la+\phi_l(a)\) is increasing, with difference
quotients in \([k_l/2,2k_l]\) for large \(l\).
The phase range meets at most \(C(k_l\tau+1)\)
neighborhoods of zeros of cosine. By the lower bound on
\(A_l\), each has phase length at most
\(C\Gamma(1+l)^{-2}\), hence parameter length at most
\(C\Gamma k_l^{-1}(1+l)^{-2}\).
This proves \eqref{eq:one-measure}. Only the real phase is
extended for this estimate.
\end{proof}

\subsection{The iteration}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We first fix the arithmetic constants in
\eqref{eq:homogeneous}, the finite reduction order, the index
\(s_0\), and a small positive width \(r_0'\) with a larger
initial strip available. The first formal perturbation in
\eqref{eq:adrift} has size \(O^\#(\tau)\).
The fixed-gap difference estimates in Sections~\ref{sec:chords}
and~\ref{sec:reduction}, and Lemma~\ref{lem:schur}, give
a bound \(C_0\tau\) for the perturbed data on width \(r_0'\).
The data kept at a step consist of the geometric
denominators and factors in Section~\ref{sec:chords},
including \(A_h\), the double amplitude, the coefficients and
matrices of the finite reduction, and the Schur rows, columns
and remainder. In particular we include \(B_b\) in its order-zero
matrix norm. Its increment bound is the order-zero case of the
exact multiplier estimates in Lemma~\ref{lem:calculus}.
It therefore gives an estimate at the working width, while
\(D^{-1/2}\) and the changes of coefficient basis give the stated
strip estimates for \(\mathcal T_\gamma\) in angular coordinates.
The reference values are taken at the circle
with the same \(a\). The bound \(C_0\tau\) also holds for
higher-order formal seeds for sufficiently small \(\tau\),
since their remaining terms have size \(O^\#(\tau^2)\) on
the larger initial strip, for any fixed seed order. Increase
\(C_0\) once to include the leading meridian perturbation.
Fix \(M\) as in Proposition~\ref{prop:normal-inverse} to
handle the bound \(2C_0\tau\). Fix the strip losses and the
large exponent used below, then choose the order \(N\) of the
formal seed. Finally shrink \(\tau\).

Let \(z_0=(\gamma_0,h_0^{\mathrm{seed}},\nu_0)\) be this
seed, expressed as a polynomial in \(a-a_*\).
By Lemma~\ref{lem:formal}, its residual on width \(r_0'\)
is \(O^\#(\tau^{N+1})\). Indeed a Taylor remainder of order
\(N+1\) on a fixed neighborhood has a first parameter
derivative of order \(N\), which is multiplied by \(\tau\) in
the family norm. The seed is in the regime \eqref{eq:wedge}
with \(\varepsilon=(a-a_*)/a_1\).
For \(j\ge0\) set
\begin{equation}\label{eq:thresholds}
 \Gamma_j=M\tau(1+2^{-j}).
\end{equation}
On \(\mathcal G_h\) form the seed diagonal \(d_{0,l}\)
and define the compact set
\[
 G_0=\{a\in\mathcal G_h: |d_{0,l}(a)|\ge
          \Gamma_0(1+l)^{-2}\text{ for all even }l\ge4\}.
\]
Every fixed even \(l\ge4\) is safe for all sufficiently
small \(\tau\), by Lemma~\ref{lem:isolation} and
\eqref{eq:exact-d}. For the larger indices, the right side
of \eqref{eq:one-measure}, divided by \(\tau\), is bounded by
\(CM((1+l)^{-2}+(1+l)^{-3})\). This sequence is summable.
Combining the fixed-index observation, this tail estimate,
and Lemma~\ref{lem:measure} gives
\begin{equation}\label{eq:seed-measure}
 |I_\tau\setminus G_0|=o(\tau).
\end{equation}

Take \(\delta_j=d/(j+1)^2\), with \(d>0\) so small that
\(4\sum_j\delta_j<r_0'/2\).
Let \(r_j\) be the working widths, starting at \(r_0'\) and
with \(r_{j+1}=r_j-4\delta_j\). Their limit \(r_\infty\) is positive. Choose the fixed inner strips for
the scalar calculations of Proposition~\ref{prop:fullinverse}
below \(r_\infty/4\).
At step \(j\) the meridian, residual and data are measured on
\(r_j\) and are defined for \(a\in G_j\).
The perturbative bounds are at most \(2C_0\tau\), the first-order
regime \eqref{eq:wedge} holds, and
\( |d_{j,l}|\ge \Gamma_j(1+l)^{-2}\) for even \(l\ge4\).
Write \(e_j=\|F(z_j)\|_{r_j,G_j}^{\#}\).

Use the right inverse of Proposition~\ref{prop:fullinverse},
with one gap \(\delta_j\), on
\[
 (-F_q,-F_A+A_hF_q,-F_W).
\]
Let \(v_j=(\delta\gamma,\delta h,\delta\nu)\) be the resulting
correction, and put \(z_{j+1}=z_j+v_j\) on \(G_j\).
In the update the row operation is frozen at \(z_j\).
By Lemma~\ref{lem:approx}, the error in the row-transformed
linear cancellation is a sum of terms containing one residual
derivative and \(\delta\theta\).
The latter is a linear combination of
\(\delta\gamma(x\pm a)\) with uniformly bounded geometric
coefficients. Differentiation of the residual and the family
loss in translating \(\delta\gamma\) fit in a further
gap \(\delta_j\). Undoing the frozen row operation multiplies
by the bounded \(A_h\). Across an additional gap, the Taylor
remainder is bounded by \eqref{eq:Taylor}. Thus before any
restriction of parameters the new residual at width
\(r_j-3\delta_j\) is bounded by
\[
 C\delta_j^{-P}
   \bigl(e_j\|v_j\|_{r_j-\delta_j,G_j}^{\#}
                   +(\|v_j\|_{r_j-\delta_j,G_j}^{\#})^2\bigr).
\]
The old tuple and \(v_j\) are both available on
\(r_j-\delta_j\). The local increment estimates, applied
with a gap at most \(3\delta_j\), control all the new tuple
on \(r_{j+1}\). This reuses the old bounds for the geometric
quotients, the diagonal and the remainder. Applied to
\(\Delta\gamma\), the estimates also control
\(\sup_k k|\Delta M_+(k,a)|_{G_j}^{\#}\).
The exact definition \eqref{eq:exact-d} gives the corresponding
low-mode change.

Enlarging one fixed exponent \(P\) and constant \(C\), put
\(B_j=C\tau^{-P}\delta_j^{-P}\).
Let \(\Delta_j\) be the maximum of the function, matrix and
branch norms of the data increments on \(r_{j+1}\) and \(G_j\).
The estimates above give
\begin{equation}\label{eq:Newton}
 \|v_j\|_{r_j-\delta_j,G_j}^{\#}+\Delta_j\le B_j e_j,\qquad
 e_{j+1}\le B_j e_j^2 ,
\end{equation}
provided the correction is small enough for the local
estimates. We increase \(B_j\) so that \(B_j e_j\)
also bounds the quantities required to be small for these
estimates. The new residual estimate holds on \(G_j\)
before it is used on \(G_{j+1}\).

To see the bounds close with the prescribed widths, let
\(\kappa>4\) be fixed and large. Since
\(\log B_j\le C'+P\log(1/\tau)+2P\log(j+1)\),
\[
 \sum_{j=0}^\infty 2^{-j-1}\log B_j
       \le C''+P\log(1/\tau),\qquad
 \sup_j 2^{-j}\log B_j\le C''+P\log(1/\tau).
\]
Taking logarithms in \eqref{eq:Newton}, or replacing \(e_j\)
by its positive recursive upper bound when it vanishes,
gives
\[
 \log e_j\le 2^j\left(\log e_0+
                         \sum_{m<j}2^{-m-1}\log B_m\right).
\]
Choose \(N\) so large that the right side, even after adding
\(\log B_j\), is at most \(-\kappa2^j\log(1/\tau)\)
for all \(j\) and small \(\tau\).
Consequently the residual, correction and each data
increment in \eqref{eq:Newton} are bounded by
\begin{equation}\label{eq:superexponential}
                         \tau^{\kappa 2^j}.
\end{equation}
The estimates apply inductively because this bound makes
the local smallness hypotheses hold at every step.
Their sum is \(O(\tau^\kappa)\).
Thus the original tuple of size \(C_0\tau\) remains
bounded by \(2C_0\tau\) as the width decreases. The
nonvanishing margins persist, the regime \eqref{eq:wedge}
holds on the fixed inner strips, and the determinant estimate
in \eqref{eq:critical} is uniform. This also proves uniform
phase bounds \eqref{eq:phase} on \(G_j\) for the new diagonal.

Define \(G_{j+1}\subset G_j\) by
\( |d_{j+1,l}|\ge\Gamma_{j+1}(1+l)^{-2}\) for every even
\(l\ge4\). These sets are closed by the parameter estimates.
To bound the new loss, \eqref{eq:superexponential} gives
\begin{equation}\label{eq:diag-inc}
 \sup_{G_j}|d_{j+1,l}-d_{j,l}|
       \le C\tau^{\kappa2^j}(1+l)^{-1}.
\end{equation}
The bound uses \eqref{eq:branches} at high indices and
\eqref{eq:exact-d} on the remaining finite set.
Put \(K_j=\lfloor\tau^{-\kappa 2^j/4}\rfloor\).
For \(l\le K_j\), multiplying \eqref{eq:diag-inc} by
\((1+l)^2\) gives at most \(C'\tau^{3\kappa 2^j/4}\).
This is less than
\(\Gamma_j-\Gamma_{j+1}=M\tau 2^{-j-1}\)
for all \(j\) when \(\tau\) is small.
No new parameter can therefore be lost to a mode \(l\le K_j\).
For the other modes apply \eqref{eq:one-measure} to
\(d_{j+1,l}\) on \(G_j\) and sum the tail:
\[
 |G_j\setminus G_{j+1}|
     \le C M\bigl(\tau^2/K_j+\tau/K_j^2\bigr).
\]
The sum over \(j\) is \(o(\tau)\).
Together with \eqref{eq:seed-measure} this proves that
\(G_\tau=\bigcap_{j\ge0}G_j\) is compact and that its
complement in \(I_\tau\) has measure \(o(\tau)\).

For \(a\in G_\tau\) the iterates converge on a common
positive strip since the correction norms are summable and
the widths are bounded below by \(r_\infty\). The formulas
of Section~\ref{sec:chords} give continuity of \(F\)
to a smaller strip. There \(F(z)=0\) since the residuals
tend to zero. In particular the limiting volume is \(4\pi/3\).
We verify explicitly that the limiting meridian gives the
claimed body. Its polar angle equals \(x+\omega(x)\) where
\[
 \omega(x)=\frac1{2i}\log\!\left(
                e^{-2ix}\frac{X(x)+iY(x)}{X(x)-iY(x)}
                             \right)
\]
is small and analytic on a fixed inner strip. The logarithm
uses the branch at one. The inverse angle is obtained by
solving \(x=y-\omega(x)\). On a smaller fixed strip,
uniform smallness of \(\omega\) and \(\omega'\) gives a
contraction in a disk of fixed radius about each \(y\).
The iterates converge holomorphically and periodically, and
\(\rho(y)=(X^2+Y^2)^{1/2}(x(y))\). This also gives uniform
control of differences of radial functions across fixed
strips, by subtracting the two fixed point equations.

On the real upper meridian, \(Y/\sin x>0\) and
\(X'/\sin x<0\) by parity, division at the simple zeros
and closeness to the circle.
The signed meridian curvature
\((X'Y''-Y'X'')/S^3\) is positive by \(C^2\)-closeness.
Thus the radius \(Y\) as a function of the axial coordinate
\(X\) is concave: its second derivative is
\((X'Y''-Y'X'')/(X')^3<0\).
The corresponding family of disks of concave radius defines
a convex body by the triangle inequality. At each pole \(Y\)
has a simple zero and \(X\) is even about the pole, so locally
\(X\) is analytic in \(Y^2\). Rotation yields a real-analytic
surface there. The rotational principal curvature is
\(-X'/(SY)>0\), with a positive limit at each pole by
the removable ratios just described. The principal curvatures
remain positive on the entire surface. The parity of
\(\gamma\) gives origin symmetry.

The normal angle \(\theta\) has derivative close to one and
covers all meridional directions. Rotation about the axis
therefore gives every unit normal in \(S^2\). Since
\(q=h_a\) and \(A_\gamma=\nu_a\), all sections in
the theorem have the asserted area. The reference value of the
area is \(\pi(1-h_*^2)>0\). The total correction is
\(O(\tau^\kappa)\), so the first-order expansions of the
seed give \eqref{eq:main-asym}, including the indicated
Legendre normalization of \(\varepsilon_a\).
The nonzero degree-two coefficient and origin symmetry
imply the body is nonspherical. Finally \(h_a\to h_*<1\)
and \(\rho_a\to1\) uniformly, giving strict containment of
\(h_aB\).
\end{proof}

\section{Comparison with a ball}\label{sec:comparison}

Use \(\langle g\rangle=(4\pi)^{-1}\int_{S^2}g\dd\omega\) for
the spherical mean. For a body with radial function \(\rho>h>0\),
averaging the parallel section areas gives
\begin{equation}\label{eq:mean-section}
 \frac{1}{4\pi}\int_{S^2} A_\rho(u,h)\dd u
                     =\pi\bigl(\langle\rho^2\rangle-h^2\bigr).
\end{equation}
This is the three-dimensional case of
\cite[Lemma~4.2, (4.4)]{KurusaOdor}. To see the normalization
directly, integrate the kernel in \eqref{eq:radial-delta} over
the normals \(u\). For \(r>h\), this integral is \(2\pi/r\)
by the coordinate \(t=u\cdot\omega\), and for \(r<h\) it is zero.
The formula follows by integrating \(2\pi r\) over
\([h,\rho(\omega)]\) and averaging in \(\omega\).
The same calculation follows by differentiating the
directional average of the cap volume, whose integrand for
fixed \(r\) is \(2\pi(1-h/r)_+\). This also justifies the
exchange of integrals in the distributional formula.

\begin{proof}[Proof of Theorem~\ref{thm:BL}]
For a body from Theorem~\ref{thm:main}, set
\[
 R_a=(h_a^2+\nu_a/\pi)^{1/2}=\langle\rho_a^2\rangle^{1/2}.
\]
The comparison ball \(R_a B\) has section area \(\nu_a\) in
each plane \(H(u,h_a)\), and \(R_a>h_a\). Since \(\rho_a\)
is nonconstant, the strict convexity of \(s\mapsto s^{3/2}\)
gives
\[
 R_a^3=\langle\rho_a^2\rangle^{3/2}
     <\langle\rho_a^3\rangle=1.
\]
Thus \(\vol(R_aB)<4\pi/3=\vol(K_a)\). Dilate both bodies
by \(t/h_a\). Their areas in corresponding sections scale by
\((t/h_a)^2\), and the cutting sphere becomes \(tB\).
The dilation preserves the strict containment, regularity and
volume ordering. Because \(\rho_a\to1\) on a common positive
strip, their radial functions approach each other in every
fixed \(C^m\) norm after dilation.
\end{proof}

The leading size of the volume discrepancy follows from the same
identity. Write \(\rho_a=1+\varepsilon_a f+g\) with
\(g=O(\varepsilon_a^2)\). Expanding \(\langle\rho_a^3\rangle=1\)
gives \(\langle g\rangle=-\varepsilon_a^2/5+O(\varepsilon_a^3)\).
It follows from \eqref{eq:mean-section} that
\begin{equation}\label{eq:area-defect}
 \begin{aligned}
 \nu_a&=\pi(1-h_a^2)-\frac{\pi}{5}\varepsilon_a^2
                              +O(\varepsilon_a^3),\\
 R_a&=1-\frac{1}{10}\varepsilon_a^2+O(\varepsilon_a^3).
 \end{aligned}
\end{equation}

\section*{AI use declaration}
OpenAI's ChatGPT and Codex were used to develop and draft the
argument and to revise the manuscript. Their mathematical
contributions include the specialization of the Legendre
root calculation in Section~\ref{sec:arithmetic}, the
section-area construction and its linearization in
Sections~\ref{sec:formal}--\ref{sec:chords}, and the
finite-order reduction, inverse estimates and Newton
argument in Sections~\ref{sec:reduction}--\ref{sec:iteration}.
They also assisted in checking the calculations and references
in the present revision.

\enlargethispage{3\baselineskip}

\end{document}